\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor,tikz}
\definecolor{ink}{RGB}{13,73,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Kikuchi Free Energies, Graph Zeta Functions and the Negative Index},
  pdfauthor={Yusuke Watanabe}}
\newtheorem*{mainresult}{Main theorem}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\B}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@paper{\def\@oddhead{\small\color{ink}Yusuke Watanabe\hfil Graph zeta functions for Kikuchi free energies\qquad\thepage}%
\let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\title{Kikuchi Free Energies, Graph Zeta Functions\\and the Negative Index}
\author{Yusuke Watanabe}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}
    \vspace{.7em}
    {\large\@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Simple connectivity of the region complex does not guarantee
convexity of the Kikuchi free energy. On \(n=8^h\) binary spins we
construct stationary beliefs with a full-support joint extension
and \(n(n-1)/8\) negative Hessian eigenvalues. Each negative direction
comes from a clique of four pair products. All cliques contribute
to a single pole of a graph zeta function.

For regions closed under nonempty intersections with standard
counting numbers, we factor the constrained Hessian determinant
into local terms and a product over closed walks between statistics.
Every walk contained in one region cancels. As we scale the
cross-covariances from zero to their actual values, a pole can either add
or remove negative directions. We give a signed count that also
accounts for a singular endpoint. A separate test characterizes
which marginal tables must be fixed for convexity, even for
arbitrary real counting numbers. Conditioning on a common region
factors the zeta function over the states of that region.
\end{abstract}

\section{Introduction}
On a tree the pairwise Bethe free energy is convex. Root the tree
and write its Bethe entropy as the entropy of the root plus the
conditional entropy of each child given its parent. Every term is
concave. A tree has no cycles, and a natural analogue for Kikuchi
regions is that every loop in the region complex contracts.
We show that even with this property the number of negative
directions can grow quadratically in the number of spins.

Label eight binary spins by the points of \(\F_2^3\). Take the
fourteen affine planes as regions, together with all their nonempty
subsets. Each triple \(x,y,z\) spans a plane with fourth point
\(x+y+z\), so every triangle is filled. For each plane \(F\) set
\[
 b_F(\sigma)=\frac{1}{16}\left(1+r\prod_{i\in F}\sigma_i\right),
 \qquad r=\tfrac34 .
\]
The product of two spins in \(F\) has correlation \(r\) with the
product of the other two. For each nonzero \(a\in\F_2^3\) the
four pairs \(\{x,x+a\}\) partition the eight points. Any two of
these pairs form a plane, so the four pair products give a clique
\(K_4\). The seven choices of \(a\) account for all 28 pairs.

In standardized coordinates each clique has a constant mode with
Hessian eigenvalue \mbox{\((1-2r)/(1+r)=-2/7\)}. Thus loops of
\emph{statistics} survive even when all loops in the region complex
contract. The seven modes reach zero together when we scale \(r\)
by \(2/3\). This produces a single pole of order seven in the
graph zeta function.

The tables are stationary for suitable four-spin potentials and
are marginals of a joint law with full support. These are separate
claims. The extending law need not be the Gibbs law of those potentials.

\subsection{The constrained free energy}
A region is a nonempty set of sites, each with a finite alphabet.
A belief on a finite family \(\cP\) consists of probability tables
\(b_R\) whose marginal on \(S\) equals \(b_S\) for every inclusion
\(S\subseteq R\) in the family. A belief is \emph{positive} if all
entries are positive and \emph{realizable} if the tables come from
one joint law. With Shannon entropy in nats, finite log potentials
\(h_R\) and counting numbers \(c_R\), the objective is
\[
 \mathcal F(b)=-\sum_{R\in\cP}\langle h_R,b_R\rangle
               -\sum_{R\in\cP}c_R H_{\mathrm{Sh}}(b_R).
\]
We take second variations on the affine space of normalized,
consistent tables. Its Hessian depends only on the entropy terms.
The negative index \(n_-\) counts strictly negative eigenvalues
with multiplicity. The \emph{region complex} is the order complex
of \(\cP\), with chains as simplices. For a family closed under
nonempty subsets it is the barycentric subdivision of the original
simplicial complex, so one may test simple connectivity on the latter.

\subsection{Main result and scope}
For the walk construction assume closure under nonempty
intersections and standard counts \(\sum_{R\supseteq S}c_R=1\)
for each \(S\in\cP\). Section~\ref{sec:zeta} scales cross-covariances
between standardized blocks by \(v\) before matrix inversion.
The resulting form \(H(v)\) runs from the identity to the constrained
Hessian. For \(0<v\le1\) the graph zeta function \(\zeta_{\cP,b}(v)\)
has a pole exactly when \(H(v)\) is singular.

\begin{mainresult}[Quadratic index on a simply connected complex]
For every integer \(h\ge1\) put \(n=8^h\) and \(m=n(n-1)/8\).
There is a simply connected region complex on \(n\) binary spins
with standard counts and maximal regions of size four. For each
\(1/2\le r<1\) it admits a stationary belief with a full-support
joint extension and four-spin moments equal to \(r\) on a fixed
subfamily of maximal regions and zero on the others.
Its zeta function has exactly one pole in \(0<v\le1\), at
\(v=1/(2r)\), of order \(m\). The constrained Hessian satisfies
\[
 \big(n_-(H(1)),\dim\ker H(1)\big)=
 \begin{cases}
    (m,0)&\text{if }1/2<r<1,\\
    (0,m)&\text{if }r=1/2.
 \end{cases}
\]
\end{mainresult}

Section~\ref{sec:many} proves the result (Theorem~\ref{thm:affine}).
For pure interactions, Proposition~\ref{prop:split} reduces the
zeta function to nonbacktracking walks on complementary subsets.
Here one can read the index directly from \(m\) copies of \(K_4\).
We also compute the sign of the pole on all \(m\) modes. In
general a pole can \emph{remove} a negative direction.

\paragraph{Walks and signs (Sections~\ref{sec:zeta}--\ref{sec:sign}).}
Under the assumptions above, Theorems~\ref{thm:zeta}
and~\ref{thm:words} give the determinant at any positive belief
and cancel each cyclic word contained in one region.
Theorem~\ref{thm:inertia} counts crossings with signs and corrects
for a singular endpoint. Two matched copies of \(K_8\) give three
simple crossings but a final index of one.

\paragraph{Fixed tables (Section~\ref{sec:tables}).}
For arbitrary finite families, real counts and alphabets of size at
least two, Theorem~\ref{thm:upper} characterizes convexity on all
fibers of selected tables. The selected regions must meet every
upper set of negative total count, and this suffices. The test stays
sharp for full-support joint laws. On a \(2\times3\) grid two
conditional probabilities suffice where a common linear constraint
needs rank three (Proposition~\ref{prop:grid}).

\paragraph{Conditioning (Section~\ref{sec:condition}).}
Adjoining a common region splits the variational problem into
conditional problems for any real counts (Proposition~\ref{prop:lift}).
With intersection closure and standard counts, the zeta function
also factors over the states of that region. For independently
varying binary Bethe slices, Theorem~\ref{thm:additive} deduces
additivity of the continuous dimension separating minima from the
separation theorem in~\cite[Theorem A]{companion}.
Ordinary clamping shares couplings and need not obey the lower bound.

\subsection{Relation to earlier work}
The cluster variation method and region graphs supply the signed
entropy sum~\cite{kikuchi,yfw}. Our walk product extends the
nonbacktracking cycle product of graph zeta theory
\cite{bass,hashimoto,ihara,stark}. Section~\ref{sec:edges}
recovers the Ihara--Bass determinant for uniform correlations.

\begin{center}\small
\begin{tabular}{@{}p{.455\linewidth}@{\hspace{.04\linewidth}}p{.485\linewidth}@{}}
\toprule
Starting point & Result here\\
\midrule
Bethe and hypergraph determinants~\cite{wf09,wf}
& Cancellation of individual cyclic words\\[3pt]
Signed crossings~\cite[Section 4]{kb}, Bethe spectra~\cite{saadestatic}
and index bounds~\cite[Lemma 5.4]{mrw}
& The form on occurrences, its signatures and the endpoint term\\[3pt]
Entropy allocation and concavity~\cite{pakzad,heskes,loh}
& Prescribed fixed tables and sharpness with fixed alphabets and
global realizability\\[3pt]
Kikuchi Hessian entries for tensor PCA~\cite[arXiv v3, Appendix D.2]{wein}
& Complementary subsets, mixed face sizes and realizable index
on simply connected complexes\\
\bottomrule
\end{tabular}
\end{center}
The determinant identity itself also follows by continuing factor
multiplicities in~\cite{wf}. The cancellation theorem identifies
what happens to each word before summation.
Appendix~\ref{app:gauge} explains which part of the spectrum of a
message update this static identity detects.

\section{Cycles and curvature in Kikuchi free energies}\label{sec:zeta}

A region can contain several correlated statistics
which also occur in other regions. The graph for the zeta function
must keep track of these occurrences. Its cycles can be nontrivial even
when the region complex is simply connected.

\subsection{The transfer on occurrences}
Let \(\cP\) be a finite collection of nonempty regions closed under
nonempty intersection. Each variable has a finite alphabet. Use positive
tables \(b_R\) with consistency under inclusion and the standard counting
numbers
\begin{equation}\label{eq:mobius}
                 \sum_{R\supseteq S}c_R=1,\qquad S\in\cP.
\end{equation}
These integers may vanish or be negative. The energy is affine.

\paragraph{One block per region.}
At each \(S\), in the space of functions modulo constants, choose a
covariance-orthonormal basis \(\phi_S\) of the orthogonal complement
of the span of functions from proper subregions. At \(R\), concatenate
these bases for \(S\subseteq R\), \(S\in\cP\). To verify that they form a
basis, start with a constant and a basis of contrasts at each site.
A nonconstant tensor product has a nonempty support \(A\), the sites
where its factors are contrasts. Assign it to the intersection of all
regions containing \(A\). This is the smallest such region. Thus the
products assigned to \(S\) complete the span of functions from its
proper subregions, modulo constants. Orthogonalizing against this
span and within the block gives the claimed basis by a triangular
change with invertible diagonal.

\emph{Fix the basis at the belief under study.} Its expectations are
then affine coordinates throughout a neighborhood. A fixed change
of coordinates acts on the Hessian by congruence, preserving inertia.
Two orthonormal choices in a block differ by a rotation or reflection,
which also preserves the determinants below.

\paragraph{One copy per occurrence.}

Use the expectations of each \(\phi_S\) once as independent coordinates.
Let \(E\) copy each block to all occurrences \((R,S)\), and put
\[
 W=\bigoplus_R c_R I,\quad P=EE^\top W,\quad
 \Sigma_R=I+U_R,\quad G_R(v)=I+vU_R,\quad G(v)=\bigoplus_R G_R(v).
\]
If \(d_S\) is the length of \(\phi_S\), put
\(d=\sum_S d_S\) and \(N=\sum_R\sum_{S\subseteq R}d_S\), summing
over regions. Then \(E\) is \(N\times d\), while \(W,P,G(v)\) act
on the \(N\) copies of scalar coordinates. The covariance
\(\Sigma_R\) of the concatenated basis need not be diagonal.
The interpolation \(G_R(v)=(1-v)I+v\Sigma_R\) keeps the individual
blocks standardized while turning on their cross-covariances. Diagonal blocks of \(U_R\) vanish, as do blocks between
comparable regions. For distinct \(S,S'\) in a common region, the block
\(C_{S S'}=\Cov(\phi_S,\phi_{S'})\) is independent of which containing
region is used, by intersection consistency. Set missing blocks
and \(C_{SS}\) to zero. With \(U=\bigoplus_R U_R\), define
\begin{equation}\label{eq:transfer}
 T=(P-I)U,\qquad H(v)=E^\top WG(v)^{-1}E .
\end{equation}
Condition~\eqref{eq:mobius} gives \(E^\top WE=I\), so \(P\) is a
projection. Since the local Hessian of negative entropy in full
expectation coordinates is the inverse covariance, \(H(1)\) is the
constrained Hessian. The local identity follows by differentiating
the Legendre transform of the finite log normalizer.

\begin{theorem}[Static zeta identity]\label{thm:zeta}
As rational functions of the walk variable \(v\),
\begin{equation}\label{eq:zeta}
 \zeta_{\cP,b}(v):=
 \frac{\prod_R\det G_R(v)^{1-c_R}}{\det(I-vT)}
   =\frac{1}{\det H(v)\prod_R\det G_R(v)^{c_R}}.
\end{equation}
In particular, evaluating the reciprocal even at a pole,
\(\zeta_{\cP,b}(1)^{-1}=\det H(1)\prod_R\det\Sigma_R^{c_R}\).
For \(0\le v\le1\), \(G(v)\succ0\) and
\(\ker H(v)\cong\ker(I-vT)\).
\end{theorem}
\begin{proof}
Use \(I-vT=(I-P)G(v)+P\). Multiplying on the right by \(G(v)^{-1}\)
and interchanging rectangular factors in a determinant gives
\[
 \frac{\det(I-vT)}{\det G(v)}
  =\det\bigl(I+E^\top W(G(v)^{-1}-I)E\bigr)=\det H(v).
\]
Both sides agree wherever the calculation is defined and hence
rationally. For the kernel use the direct sum of the images of
\(P\) and \(I-P\). A null vector is precisely \(G(v)^{-1}Ex\)
with \(H(v)x=0\). Both \(I\) and \(\Sigma_R\) are
positive definite, the latter by full support and independence of
the basis modulo constants. Their convex combination is positive
definite throughout the interval.
\end{proof}

\paragraph{Relation to the Bethe--zeta formula.}
There is a second derivation from the matrix-weighted hypergraph
formula of Watanabe and Fukumizu~\cite[Theorems 6--7]{wf}.
Give factor \(R\) a positive integer multiplicity \(m_R\), use
statistics as vertices and \(vU_R\) for the transitions within a
factor. With \(W_m=\bigoplus_R m_R I\), \(P_m=EE^\top W_m\),
the subspace constant on copies has transfer \((P_m-I)U\).
On the sum-zero subspace for factor \(R\) the transfer has
\(m_R-1\) copies of \(-U_R\). Canceling these determinants in
the hypergraph formula leaves
\[
 \det(I-v(P_m-I)U)=
 \det G(v)\det\big(I-E^\top W_mE+E^\top W_mG(v)^{-1}E\big).
\]
This is polynomial in the multiplicities. Agreement on the positive
integer grid permits substitution of \(m_R=c_R\), giving
\eqref{eq:zeta}. The continuation is made after cancellation.
The next step identifies which closed words actually contribute.

\subsection{Cancellation within a region}
Put a directed edge from block \(S'\) to block \(S\) if
\(C_{S S'}\ne0\). Attach the rectangular matrix
\[
 (L_{S S'})_{R',R}=\one_{\{R\supseteq S\}}
                       (c_R-\one_{\{R'=R\}}),\qquad R'\supseteq S,\quad R\supseteq S'.
\]
The corresponding block of \(T\) is \(L_{S S'}\otimes C_{S S'}\).
For a closed word \(p\), use \(L_p,C_p\) for the products in traversal
order, composing the first step on the right. A word is primitive if it is not a power of a shorter word. Identify rotations
but keep the two orientations distinct unless they are rotations.
For a word based at \(S\), \(L_p\otimes C_p\) acts on
\(\mathbb R^{m_S}\otimes\mathbb R^{d_S}\), where \(m_S\) counts
the regions containing \(S\). There are no loops of length one
because \(C_{SS}=0\).

\begin{theorem}[Cycle product]\label{thm:words}
As a formal expansion at zero, convergent for sufficiently small
\(|v|\),
\[
 \zeta_{\cP,b}(v)=
 \prod_{\substack{[p]\ \mathrm{primitive}\\
          \text{no region contains every block of }p}}
      \det\big(I-v^{|p|}L_p\otimes C_p\big)^{-1}.
\]
\end{theorem}
\begin{proof}
\emph{Step 1. Sum the occurrence labels.}
Expand \(-\log\det(I-vT)=\sum_{j\ge1}v^j\tr(T^j)/j\).
For a rooted block word of length \(j\) the weight is
\(\tr L_p\,\tr C_p\). In each occurrence factor expand
\(c_R-\one_{\{R'=R\}}\), marking a cut whenever \(c_R\) is used.
For a step \(S_i\to S_{i+1}\), the source label \(R_i\) contains
both blocks. The negative term forces \(R_{i+1}=R_i\).
The positive term weights \(R_i\) by \(c_{R_i}\) and frees the next
label, so put the cut at \(S_{i+1}\). With \(a>0\) cuts a segment
from \(S_i\) to \(S_k\) has one label for steps \(i,\ldots,k-1\),
weighted just once at the last step.
Each segment, including both ends, contributes the sum of \(c_R\)
over regions containing its blocks. By intersection closure and
\eqref{eq:mobius} the sum is one when such a region exists and zero
otherwise. The sign is \((-1)^{j-a}\). With no cuts the contribution
is \((-1)^j\) times the number of regions containing the whole word.

\emph{Step 2. Remove all words contained in one region.}
For each rooted word collect the coefficients of the common
factor \(v^j\tr C_p/j\).
If \(\mathcal R_p\) is the set of regions containing the whole word,
the numerator in \eqref{eq:zeta} contributes
\((-1)^{j+1}\sum_{R\in\mathcal R_p}(1-c_R)\) to that coefficient
by expanding \(\log\det(I+vU_R)\). Adding this to the no-cut term
replaces \(|\mathcal R_p|\) by \(\sum_{R\in\mathcal R_p}c_R\). For a
word contained in one region every cut pattern is now allowed and
the contributions sum to \((1-1)^j\). For any other word the numerator
contributes nothing. Repeating a word visits the same set of blocks, so a word and
all its powers fall on the same side of the cancellation.

\emph{Step 3. Group repetitions.}
A primitive word of length \(d\) repeated \(l\) times has \(d\)
rootings, leaving the coefficient \(1/l\). Summing over \(l\)
recovers the log determinant in the product. Finite alphabet and
block sizes give an exponential bound on absolute contributions by
length, hence convergence near zero.
\end{proof}

\paragraph{A triangle before and after filling.}
Take three binary sites, their singletons and the three pairs.
Use uniform marginals on spins \(\sigma_i=\pm1\) and
\(b_{ij}=(1+r\sigma_i\sigma_j)/4\) with \(r=1/2\).
There are six independent coordinates and twelve occurrences.
For instance the spin at 1 occurs in \(1,12,13\). Each pair also
has one private contrast. Only the three spin blocks communicate,
with \(C_{ij}=r\). In \(L_{2,1}\), with rows \(2,12,23\) and columns
\(1,12,13\), the only nonzero column is \(12\), equal to
\((1,0,1)^\top\). Its zero prevents an immediate return.
Now add \(123\) with table
\[
 b_{123}=2^{-3}\bigl(1+r(\sigma_1\sigma_2+
                           \sigma_2\sigma_3+\sigma_3\sigma_1)\bigr).
\]
This positive table preserves the pair marginals. The counts change
from \(+1\) on pairs and \(-1\) on sites to \(+1\) on the triple
and zero elsewhere.

For each rooted word (return implicit), sum the coefficients of
\(\tr C_p\) by number of cuts. Column zero includes the numerator correction.
\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Word & Regions & 0 & 1 & 2 & 3 & Sum\\
\midrule
\(12\) & Either family & \(1\) & \(-2\) & \(1\) & -- & 0\\
\(123\) & Without triple & 0 & 0 & 0 & 1 & 1\\
\(123\) & With triple & \(-1\) & 3 & \(-3\) & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}
Without the triple, two consecutive steps of \(123\) cannot share
a region, so only three cuts survive. The two oriented
triangles are the only contributing primitive words, giving
\(\zeta(v)=(1-v^3r^3)^{-2}\). After filling, every word lies in
the triple and \(\zeta(v)=1\). Neither function has a pole on
\([0,1]\), so \(H(v)\) stays positive definite from \(H(0)=I\).
The cycle product changed even though both indices are zero.

\subsection{Binary edges and the Ihara--Bass formula}\label{sec:edges}
The general construction recovers the usual Bethe determinant
\cite{wf09,wf}. We record the normalization used in later examples.
For a finite simple undirected graph \(G=(V,E_G)\) with vertex and
edge regions, let \(r_{ij}\) denote the Pearson correlation of its
two binary spins under the edge table. On directed edges put
\[
 (Sp)_{i\to j}=\sum_{k\sim i,\ k\ne j}p_{k\to i},\qquad
 \B_z=\diag(z)S,
\]
where the undirected weights \(z_{ij}\) are used in both orientations.
For \(|z_{ij}|<1\) define
\begin{equation}\label{eq:A}
 A(z)[x]=\sum_i x_i^2+
 \sum_{ij\in E_G}\frac{z_{ij}^2(x_i^2+x_j^2)-2z_{ij}x_ix_j}{1-z_{ij}^2}.
\end{equation}
An edge-private statistic has zero covariance
with both endpoints. The edge block between endpoints is their
normalized correlation. Each edge has coefficient one, so an immediate
return through the same factor is suppressed. The inverse covariance
of each standardized pair has diagonal \(1/(1-r_{ij}^2)\) and
off-diagonal \(-r_{ij}/(1-r_{ij}^2)\). Including the singleton
coefficients \(1-\deg i\) gives \(H(1)=A(r)\oplus I\), the identity
on private statistics. The cycle product is \(\det(I-v\B_r)^{-1}\), giving in particular
\begin{equation}\label{eq:ihara}
 \det(I-\B_r)=\det A(r)\prod_{ij}(1-r_{ij}^2).
\end{equation}
For constant correlation \(r_{ij}=t\), the vertex matrix
\((1-t^2)A(r)\) equals \(I-tA_G+t^2(D_G-I)\), where \(A_G\)
and \(D_G\) are the adjacency and degree matrices. Thus
\eqref{eq:ihara} gives the Ihara--Bass identity of rational functions
\[
 \det(I-tS)=(1-t^2)^{|E_G|-|V|}
             \det\big(I-tA_G+t^2(D_G-I)\big).
\]
The left side comes from the directed-edge
operator of Hashimoto~\cite{hashimoto}. Its reciprocal is the product of
\((1-t^{|p|})^{-1}\) over primitive nonbacktracking cycles up to
rotation, with backtracking forbidden also at the last-to-first step. The edge weights in
\eqref{eq:ihara} allow distinct variables on distinct edges,
as in the edge zeta function of Stark and Terras~\cite{stark}.

The variables in our cycle product index walks between statistics.
The inclusion zeta transform on a poset, used for instance in
Peltre's homological approach~\cite{peltre}, has a different domain
and purpose. No message update schedule enters \eqref{eq:zeta}.
Appendix~\ref{app:gauge} derives the correction needed to compare
this determinant to that of a particular generalized BP update.

\section{Recovering the negative index}\label{sec:sign}
\subsection{A crossing in the opposite direction}
Even in an attractive pairwise model a pole can \emph{remove} a
negative direction. Join two copies of \(K_8\) by a perfect matching
and take uniform correlations \(3/4\) at zero magnetization.
The adjacency eigenvalues are \(8,6,0,-2\) with multiplicities
\(1,1,7,7\), by decomposing into symmetric and antisymmetric vectors
across the two copies. On an adjacency eigenspace of eigenvalue
\(\lambda\), \(A(r)\) has eigenvalue
\((1+7r^2-\lambda r)/(1-r^2)\), \(r=3v/4\).
The numerator on the constant mode factors as \((1-r)(1-7r)\).
On the mode changing sign across the matching it has two roots in
the interval. The remaining modes stay positive throughout.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Mode & \(r=3v/4\) at the pole & Index change & Index just after\\
\midrule
Constant & \(1/7\) & \(+1\) & 1\\
Opposite signs & \((6-\sqrt8)/14\) & \(+1\) & 2\\
Opposite signs & \((6+\sqrt8)/14\) & \(-1\) & 1\\
\bottomrule
\end{tabular}
\end{center}
The last crossing restores positive curvature in a direction
that had already become negative. Counting poles with their
multiplicities would give three.

\subsection{The form on occurrences}
Remove occurrence rows and columns belonging to zero counting
numbers, retaining each statistic wherever else it occurs. Such
columns do not feed other regions and the removed determinant factors
\(\det G_R(v)\) are positive on \([0,1]\). In the reduced occurrence
space \(W\) is nonsingular. Let
\[
 K=\ker E^\top W,\qquad B=W|_K,\qquad T_K=T|_K .
\]
The form \(B\) is nondegenerate since \(\im E\) is \(W\)-positive,
and \(\im T\subseteq K\). With restrictions of forms understood,
\begin{equation}\label{eq:indef}
               B(I-vT_K)=(WG(v))|_K
\end{equation}
is symmetric.

As \(v\) increases from zero, an interior pole can increase or
decrease the index. The form \(B\) supplies the sign. At \(v=1\)
we must also exclude directions that have reached zero.

\begin{theorem}[Signed pole count]\label{thm:inertia}
On the real generalized eigenspace of \(T_K\) at \(\lambda\ge1\)
write \(B_\lambda,T_\lambda\) for the restrictions and
\((p_\lambda,q_\lambda)\) for the positive and negative indices of
\(B_\lambda\). With a missing endpoint term read as zero,
\[
 n_-(H(1))=\sum_{\lambda>1}(q_\lambda-p_\lambda)
       +q_1-n_-\big(B_1(I-T_1)\big)-\dim\ker(I-T_1).
\]
\end{theorem}
\begin{proof}
\emph{Step 1. Compare two eliminations.}
Take \(M=WG(v)\), \(V=WE\), so \(H(v)=V^\top M^{-1}V\).
Writing \(\sim\) for congruence, elimination gives
\[
 \begin{pmatrix}M&V\\V^\top&0\end{pmatrix}
 \sim \begin{pmatrix}M&0\\0&-H(v)\end{pmatrix}.
\]
On each region \(M\) is a nonzero scalar times a positive definite
matrix, so the negative index of the bordered matrix is \(n_-(W)+n_+(H(v))\).
Alternatively separate \(\ker V^\top\) from a complement.
The complement pairs invertibly with the multiplier variables.
Eliminating this hyperbolic block leaves the restriction of \(M\)
to \(K\), since the complement-complement block of the inverse of
the paired block vanishes. The multiplier block contributes one
negative direction per independent coordinate. Also
\(K=(\im E)^{\perp_W}\) and \(W\) is positive on \(\im E\), so
\(n_-(W)=n_-(B)\). Equating the counts gives
\[
 n_-(H(v))=n_-(B)-n_-(B(I-vT_K))-\dim\ker H(v).
\]

\emph{Step 2. Localize the change of inertia.}
By \eqref{eq:indef}, \(T_K\) is self-adjoint for \(B\).
Primary spaces for distinct real irreducible factors are orthogonal
because a power of one factor vanishes on its own primary space and is
invertible on the other. Their restrictions are therefore nondegenerate.
Factors without a real root in \([1,\infty)\) give no change along
the path. For \(\lambda>1\), write \(T_\lambda=\lambda I+N\)
with \(N\) nilpotent. The form
\(B_\lambda((1-\lambda)I-tN)\) stays symmetric as \(t\) decreases
from one to zero. Its determinant is
\(\det(B_\lambda)(1-\lambda)^{p_\lambda+q_\lambda}\ne0\).
At zero the form is \((1-\lambda)B_\lambda\), of negative index
\(p_\lambda\), giving the contribution \(q_\lambda-p_\lambda\).
The endpoint is kept as it stands, with the kernel identified by
Theorem~\ref{thm:zeta}.
\end{proof}

In the example of the two cliques each pole is simple and there
is no endpoint term. The three one-dimensional forms at the
reciprocal pole locations have signs \(-,-,+\), respectively,
since their contributions \(q_\lambda-p_\lambda\) are \(+1,+1,-1\).

\section{Convexity after fixing marginal tables}\label{sec:tables}
\subsection{Changing the negative counting numbers}
An alternative parameter counts directions without signs. Write
\(W=W_+-W_-\) for its positive and negative parts and put
\[
 H_+=E^\top W_+G(1)^{-1}E,\qquad H_-=E^\top W_-G(1)^{-1}E .
\]
Then \(H(1)=H_+-H_-\). All maximal regions have coefficient one,
so \(H_+\succ0\) and \(H_-\succeq0\). Define \(T(z)=T+(z-1)EE^\top W_-\). Then
\begin{equation}\label{eq:pencil}
 \mathcal{Z}(z)=\frac{\det(I-T(0))}{\det(I-T(z))}
            =\frac{\det H_+}{\det(H_+-zH_-)}.
\end{equation}
Indeed \(I-T(z)=(I-P)G(1)+EE^\top(W_+-zW_-)\).
Right multiplication by \(G(1)^{-1}\) reduces the determinant
as in Theorem~\ref{thm:zeta}. The eigenvalues \(\mu\) of
\(H_+^{-1/2}H_-H_+^{-1/2}\) are nonnegative. Each contributes
\((1-z\mu)^{-1}\) to \(\mathcal{Z}\), whence
\begin{equation}\label{eq:poles}
 n_-(H(1))=\#\{\text{poles of }\mathcal{Z}\text{ in }(0,1)\},
 \qquad \dim\ker H(1)=\operatorname{ord}^{\mathrm{pole}}_{z=1}\mathcal{Z}.
\end{equation}
Poles are counted with multiplicity. The parameter \(z\) scales
negative entropy coefficients. The preceding cancellation of words
is specific to the walk parameter \(v\).

\subsection{A uniform threshold after fixing tables}
On a fiber we restrict the two forms in \eqref{eq:pencil}, leaving
the transfer matrix alone. How early can the first pole occur?

\paragraph{Assumptions for the fiber test.}
We now drop both intersection closure and the standard count rule.
Take any finite family of nonempty regions with inclusion
consistency and alphabets of size at least two. Write \(c_R=a_R-d_R\)
with \(a_R,d_R\ge0\) and \(a_R>0\) on every maximal region. Adding one to
both parts of the usual positive-negative split works for any real
counts. Let \(D_0\) be the downward closure of the selected regions.
On the space \(Y\) of consistent zero-mass variations \(f\) vanishing
on \(D_0\), define
\[
 I_R(b;f)=\sum_x f_R(x)^2/b_R(x),\qquad
 I_{a,b}[f]=\sum_R a_R I_R(b;f),\quad I_{d,b}[f]=\sum_R d_R I_R(b;f).
\]
For these Fisher forms let \(z_*(b)\) be the first positive pole of
\(\det I_{a,b}/\det(I_{a,b}-zI_{d,b})\) on \(Y\), or infinity if none exists.
The determinant on the zero space is one. An upper set contains all supersets of its members in the family.

\begin{theorem}[Sharp upper-set test for fixed tables]\label{thm:upper}
The free energy is convex on every fiber of the selected tables
if and only if every upper set \(L\) with \(\sum_{R\in L}c_R<0\)
contains a selected region. More precisely, over positive consistent
beliefs with the values of those tables allowed to vary,
\[
 \sup_b z_*(b)^{-1}
  =\max_{\substack{\emptyset\ne L\subseteq\cP\setminus D_0\\L\text{ upper}}}
        \frac{\sum_{R\in L}d_R}{\sum_{R\in L}a_R}.
\]
An empty maximum is zero. The same supremum is obtained if one
restricts \(b\) to marginals of full-support joint laws and takes
the supremum of \(I_{d,b}[f]/I_{a,b}[f]\) only over nonzero \(f\in Y\)
induced by a global signed measure, with value zero if none exist.
\end{theorem}
\begin{proof}
On the zero space the reciprocal is zero. Otherwise the positive
maximal terms make \(I_{a,b}\) positive definite by consistency.
The reciprocal is the largest Rayleigh quotient \(I_{d,b}[f]/I_{a,b}[f]\).
Cauchy--Schwarz under marginalization gives \(I_S\le I_R\)
for \(S\subseteq R\). Every strictly positive superlevel set is
an upper set disjoint from \(D_0\). Integrating these indicator
vectors proves the upper bound. This is the entropy allocation
direction of the criterion~\cite{pakzad,heskes,loh}.

Fix a nonempty eligible \(L\). Designate two symbols \(0,1\) at
each site and choose a law \(p\) supported on exactly the configurations
that are not all ones on any minimal member of \(L\).
Then \(p_R(\one_R)=0\) precisely for \(R\in L\), by extending an
allowed cell with zeros. Write \(x^A\) for ones on \(A\) and zeros
elsewhere, and \(x^*\) for all ones. If the maximal fixed regions
are \(S_1,\ldots,S_m\), \(m>0\), let
\[
 f=\delta_{x^*}+\sum_{\emptyset\ne I\subseteq[m]}
             (-1)^{|I|}\delta_{x^{\cap_{i\in I}S_i}}.
\]
For \(m=0\) take \(f=\delta_{x^*}-\delta_{x^\emptyset}\).
The mass is zero, and pairing the terms with and without \(j\)
shows \(f_{S_j}=0\). The ones of every correcting atom are contained in a fixed
region and so cannot contain a member of \(L\). Hence each such
atom is allowed.
For uniform law \(u_0\) take
\(p_\eps=(1-\eps)p+\eps(1-\eps)\delta_{x^*}+\eps^2u_0\).
The only cells with a nonzero variation and vanishing limiting
mass are the all-ones cells of regions in \(L\). Each has mass
asymptotic to \(\eps\) and variation one. Hence
\(\eps I_R(p_\eps;f)\to\one_{\{R\in L\}}\), proving sharpness.
An upper set meets \(D_0\) exactly when it contains a selected
region, by upward closure. Thus the maximum is at most one precisely
under the stated test. Convexity follows by the Hessian test and
\eqref{eq:poles}. For the closed boundary, mix two points on a
fiber with the same positive law and pass to the limit.
\end{proof}

\subsection{What a conditional table saves}\label{sec:plaquettes}
Define the \emph{linear retention rank} as the least rank of a
single linear statistic of the tables making the objective convex
on every fiber. Rank is measured on the consistent tangent space.
Its kernel must avoid every negative subspace of every interior
Hessian. More generally, the Hessians must all be nonnegative on
that same kernel, so the index of any positive sum is a lower bound.

A small grid shows why the sum matters. Take two rows of
three square plaquettes on binary variables, with open boundary and
the standard counting numbers. The six faces have coefficient one,
the seven shared edges have coefficient minus one, and the two
interior vertices \(u,w\) have coefficient one. Other coefficients
are zero. The central shared edge is \(uw\) in Figure~\ref{fig:grid}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.36cm,y=1.23cm,font=\small]
 \draw[black!55] (0,0) grid[xstep=1.36cm,ystep=1.23cm] (3,2);
 \draw[very thick,orange!64!black] (1,1)--(2,1);
 \foreach \i in {0,...,3}
  \foreach \j in {0,...,2}
    \fill[black!75] (\i,\j) circle (1.6pt);
 \node[above left=1pt] at (1,1) {\(u\)};
 \node[above right=1pt] at (2,1) {\(w\)};
 \draw[->,black!55] (3.33,1)--(4.15,1);
 \begin{scope}[xshift=5.92cm]
 \foreach \a/\b/\c/\d in {0/1/1/1,1/1/2/1,2/1/2/0,2/0/1/0,1/0/0/0,0/0/0/1}
   \draw[->,thick,ink,shorten >=4pt,shorten <=4pt]
        (\a+.5,\b+.5)--(\c+.5,\d+.5);
 \draw[dashed,thick,orange!64!black] (1.5,.5)--(1.5,1.5);
 \foreach \i in {.5,1.5,2.5}
   \foreach \j in {.5,1.5} \fill[ink] (\i,\j) circle (2.3pt);
 \node[right=2pt,orange!64!black] at (1.5,1) {\(uw\)};
 \end{scope}
\end{tikzpicture}
\caption{The six plaquettes and their adjacency graph. Setting aside
the dashed adjacency across \(uw\) leaves a cycle. At each dot
follow the outgoing arrow to the neighboring face. The edge shared
with that neighbor is assigned to the face at the tail.}\label{fig:grid}
\end{figure}

\begin{prop}[Two conditional probabilities versus three linear coordinates]\label{prop:grid}
On this grid the following statements hold.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item The maximum negative index at a positive belief is two.
\item Fixing \(b(\sigma_w=1\mid\sigma_u=x)\) for \(x=\pm1\)
gives convex fibers on the positive domain.
\item The linear retention rank is three, attained by \(b_{uw}\).
\item A positive sum of Hessians has at least three negative
directions for a suitable choice of beliefs.
\end{enumerate}
\end{prop}
\begin{proof}
\emph{Upper bounds.} Write \(q_R=-H_{\mathrm{Sh}}(b_R)\). The adjacency graph of the faces with the
central adjacency removed is a six-cycle. Orient it cyclically, so
each face \(F\) has one outgoing shared edge \(e(F)\). The entropy
part of the free energy is
\[
       \sum_F(q_F-q_{e(F)})+q_w-(q_{uw}-q_u).
\]
Each difference \(q_F-q_{e(F)}\) is a negative conditional
entropy and hence convex by marginalization of the Fisher form.
The singleton term \(q_w\) is convex as well. At fixed conditional
probabilities the last parenthesis is linear in \(b_u\), and the
constraints are affine of codimension at most two. This bounds
the pointwise negative index by two and proves both upper bounds.

\emph{Two directions at one belief.} Color the lattice black and white, putting one shared spin \(A\)
at all black sites and another \(B\) at all white sites. The map
from the joint law \(p\) of \(A,B\) to the resulting family of
marginals is affine. On it the entropy part reduces to
\[
             6q_{AB}-7q_{AB}+q_A+q_B=-I_p(A;B).
\]
At a positive correlated table identify a tangent with its centered
score in \(L^2(p)\). The Hessian of this restriction is
\(-I+P_A+P_B\), where \(P_A,P_B\) are the orthogonal projections
onto the centered one-spin spaces. Its eigenvalues are
\(-1,\pm|\operatorname{corr}(A,B)|\), by diagonalizing on the span
of the two standardized spins and its orthogonal complement. There
are two negative directions. Although the face tables have zeros,
mixing the embedded law with a small uniform component preserves
these two directions by continuity on the original support. The
variations vanish identically on the added cells.

\emph{Three directions in a sum.} Any nonzero table variation \(f\) has \(f(x,y)\ne0\) for some cell.
Put mass \(\eps\) there and divide the remainder equally among
the other cells. The second variation of the restriction is then
\(-f(x,y)^2/\eps+O(\|f\|^2)\), since both marginal probabilities
stay bounded away from zero. Sum these forms over the four choices
of the small cell. For small fixed \(\eps\) the result is
negative definite on the three-dimensional tangent. The same
uniform perturbation as above makes all beliefs positive while
preserving this property. A linear map with convex fibers must have
kernel disjoint from this negative subspace, proving the claim.
\end{proof}

Thus the negative index of a sum gives a stronger lower bound on
the rank of a common linear constraint than any one Hessian does. Conditional probabilities can use different
tangent kernels on different fibers.

\section{Conditioning on a common region}\label{sec:condition}
\subsection{The variational decomposition}
For the variational identity alone take any finite family \(\cP\) with real counting numbers.
Adjoin a common variable \(C\) (the core), disjoint from the base variables,
with \(Q\) possible states, to each region and add
\(C\) itself with coefficient \(1-\sum_R c_R\).
For any positive lifted belief, write \(p_s\) for the mass of state
\(s\) of \(C\) and \(b^s_R\) for the corresponding conditional table.
The chain rule gives
\begin{equation}\label{eq:lift}
 \widetilde{\mathcal F}(p,b^1,\ldots,b^Q)
       =\sum_s p_s\log p_s+\sum_s p_s\mathcal{F}_s(b^s),
\end{equation}
where the energy in each slice includes any term depending only on
the state of \(C\). Consistency is precisely consistency of the
conditional tables separately in each slice. Put \(\Lambda_s=-\min \mathcal{F}_s\). For example, when
\(C\) encodes a tuple of fixed spins on \(D\subseteq V\), take
vertex and edge regions of \(G[V\setminus D]\) on the base.
Interactions incident to \(D\) become fields or constants given
\(C=s\). An empty base gives an exact finite sum.

\begin{prop}\label{prop:lift}
With finite energies, global minimizers of the lift are arbitrary
tuples of conditional global minimizers with masses
\(p_s=e^{\Lambda_s}/\sum_{s'}e^{\Lambda_{s'}}\). Its minimum value is
\(-\log\sum_s e^{\Lambda_s}\). A lifted belief is interior precisely when all \(p_s>0\)
and every conditional table is positive. Such a belief is stationary
precisely when each slice is stationary and its mass is proportional
to \(\exp(-\mathcal{F}_s(b^s))\). The slice indices and nullities then add.
\end{prop}
\begin{proof}
For fixed conditional tables minimize first over \(p\). The optimal
masses are positive and the resulting value is strictly increasing
in every \(\mathcal{F}_s\). The same minimization over the closed
simplex covers beliefs in which some states initially have zero
mass, because their conditional tables can be chosen arbitrarily.
At an interior stationary point all conditional differentials vanish,
so there are no mixed second variations between conditional coordinates
and masses. The mass block is positive definite on the simplex tangent,
and each conditional Hessian is scaled by \(p_s>0\).
\end{proof}

\subsection{Factorization over a common region}
Suppose now the base is intersection-closed with the standard
coefficients of \eqref{eq:mobius}. The lifted family then satisfies
the same conditions. Choose an orthonormal basis on the core
and, for each slice \(s\), lift each centered basis function
\(\phi_R^s\) to \(\one_{\{C=s\}}\phi_R^s/\sqrt{p_s}\).
These lifts span the conditional directions, are orthogonal to the
core, and have zero cross-covariances across slices. They respect
the proper-subregion decomposition. Copying preserves this splitting.
Thus \(G(v)\) and \(H(v)\) are direct sums of the conditional blocks
and identity blocks for the core. The core coefficient sum is one.
Theorem~\ref{thm:zeta} yields the rational identity
\begin{equation}\label{eq:factor}
             \zeta_{\mathrm{lifted}}(v)=\prod_{s=1}^Q\zeta_{\cP,b^s}(v).
\end{equation}
In particular the index and nullity add even away from stationarity
in the affine expectation coordinates. At a stationary point this
agrees with Proposition~\ref{prop:lift}.

\subsection{Independent conditional models}
The factorization gives one set of coordinates per slice. How many
coordinates suffice to distinguish competing minima of the lift?
For one binary Bethe slice Watanabe computes this dimension
in~\cite[Definition 1.2 and Theorem A]{companion}.
We show how to transfer that result to the lift, where the core
masses also vary with the model.

Let \(G\) be a finite simple undirected base graph, with spins in \(\{-1,1\}\) and log
potentials \(J_{ij}\sigma_i\sigma_j,h_i\sigma_i\). In a box of
weights \(0\le w_{ij}<1\), each \(t_{ij}=\tanh J_{ij}\) varies
independently in \([-w_{ij},w_{ij}]\). Write
\[
 \kappa_w=\min\{|D|:\rho(\B_w(G-D))\le1\}
\]
where \(G-D\) deletes \(D\) and all incident edges. The radius of an
empty arc space is zero. For each state \(s\) use its own
parameters \((J^s,h^s)\) and add a constant \(e_s\in\R\) to
\(\mathcal F_s\). These constants are the core energies. The
parameter space is the product of the coupling boxes, Euclidean
field spaces and \(\R^Q\), with their usual topologies.
A statistic with values in
\(\R^d\) must be continuous in the parameters and the lifted belief
together and injective on the specified set at each fixed model.
Continuity is required only on this domain.
The dimension is the least such \(d\), allowing \(d=0\).

\begin{theorem}[Separation for independent slices]\label{thm:additive}
Suppose the base is binary pairwise Bethe and the slice parameters
vary independently in boxes with upper weights \(w_s\), arbitrary
finite fields, and arbitrary finite core energies. The minimum
dimension of a jointly continuous statistic separating global
minimizers of the lift is \(\sum_s\kappa_{w_s}\). This is unchanged
if separation is required on all interior stationary points.
\end{theorem}

For \(Q=1\) the assertion about global minima is exactly the
dimension equality in Theorem A of~\cite{companion}. The proof
for general \(Q\) uses that theorem on a disconnected graph.
It does not require a general additivity law for continuous statistics.

\begin{proof}
Take the disjoint union \(\widehat G=\bigsqcup_{s=1}^Q G_s\) of
copies of \(G\) with weights \(\widehat w|_{G_s}=w_s\).
For a deletion set \(\widehat D=\bigsqcup_s D_s\), the remaining
nonbacktracking matrix is block diagonal. Thus
\[
 \rho(\B_{\widehat w}(\widehat G-\widehat D))
     =\max_s \rho(\B_{w_s}(G_s-D_s)),\qquad
 \kappa_{\widehat w}=\sum_s\kappa_{w_s}.
\]
If the base is empty the masses alone determine the unique optimum,
so suppose it is nonempty.

For the lower bound set the core energies to zero.
Independence gives the entire interaction box and field space on
\(\widehat G\). Its Bethe objective is a sum, so a minimizer is
a tuple \((b^s)_s\) of slice minimizers. By Proposition~\ref{prop:lift}
the map
\[
 (b^s)_s\longmapsto
 \bigl(p_s,\, (p_s b_R^s)_R\bigr)_s,\qquad
 p_s=\frac{\exp(-\mathcal F_s(b^s))}
             {\sum_j\exp(-\mathcal F_j(b^j))}
\]
gives a lifted minimizer. This map is jointly continuous in the
model and the tuple. It is injective for each model because every
\(p_s\) is positive. A separating statistic for the lift therefore
pulls back to one on \(\widehat G\). Theorem A of~\cite{companion}
forces \(d\ge\kappa_{\widehat w}\).

For the upper bound choose optimal \(D_s\) and retain the conditional
magnetizations on them. These depend continuously on positive lifted
beliefs. By~\cite[Lemma 2.1 and Corollary 3.2]{companion}, all slice
minimizers are interior and these means distinguish even the
interior stationary points in each slice. Proposition~\ref{prop:lift}
then determines the masses for arbitrary core energies. This proves
both assertions since every lifted minimizer is interior.
\end{proof}

For ordinary clamping all slices share the internal couplings,
and the fields come from one boundary model. This restricts the
parameter set on \(\widehat G\), so the lower bound need not apply.
The factorization \eqref{eq:factor} holds in both settings.

By Perron--Frobenius, the sum in Theorem~\ref{thm:additive} is the
fewest deletions across slices that make
\(\prod_s\det(I-v\B_{w_s}(G-D_s))^{-1}\) pole-free in \((0,1)\).
This expression uses the upper weights at
zero magnetization. In \eqref{eq:factor} we use actual correlations.

\section{Higher-order interactions and realizable curvature}\label{sec:many}

Return to the standard counts \eqref{eq:mobius}.
Use spins \(\sigma_i\in\{-1,1\}\).
Take an antichain of maximal faces and include all
their nonempty subfaces. Write \(X_A=\prod_{i\in A}\sigma_i\). Give
each maximal face \(F\) the table
\begin{equation}\label{eq:pure}
                  b_F(\sigma)=2^{-|F|}(1+r_F X_F),\qquad |r_F|<1 .
\end{equation}
All proper marginals are uniform. The nonconstant part of
\(\log b_F\) is \((\atanh r_F)X_F\), so these are stationary beliefs
for a model with just those log potentials.

\begin{prop}\label{prop:split}
Build a graph on nonmaximal nonempty faces with an edge \(AB\) of
weight \(r_F\) for every unordered split \(F=A\sqcup B\) into
nonempty sets. The walk zeta function equals
\(\det(I-v\B_r)^{-1}\) on this graph. In standardized coordinates
the Hessian is the direct sum of \(A(r)\) on the graph and one
unit direction per maximal face.
\end{prop}
\begin{proof}
Use \(X_A\) for each proper face and the centered, standardized
\(X_F\) on maximal faces. The covariance of two distinct proper
subsets in \(F\) is nonzero only if their symmetric difference is
\(F\), equivalently they are complementary. Each such pair contributes
a two-by-two block of \(G_F(v)\) with diagonal one and off-diagonal
\(vr_F\). Proper-region matrices are identities. The proper-region
coefficients above \(A\), including \(A\), sum to one minus its
degree in the split graph. This gives the stated form with \(vr\)
at parameter \(v\). The covariance determinants give exactly the
edge factors of \eqref{eq:ihara}.
\end{proof}

For all subsets up to one fixed maximal order, the unstandardized
entries agree with the pre-approximation Hessian in
Wein, El Alaoui and Moore~\cite[arXiv v3, Appendix D.2.2, Eq.~(37)]{wein}.
The splitting description permits different maximal orders and
identifies the cycles. The two examples below distinguish local
consistency from realizability.

\subsection{The boundary of a tetrahedron}\label{sec:tetra}
Use the four triples on four spins with common parameter \(r\).
The split graph is \(K_4\) with each edge subdivided once. The two-set
\(A\) lies on the edge between the two vertices of its complement.
With \(s=(vr)^2\) the inverse zeta function is
\[
   (1-s^2)^2(1-3s+2s^2)(1+s+2s^2)^3,
\]
by doubling walk lengths and using the adjacency spectrum
\(3,-1,-1,-1\). For the Hessian at \(v=1\), multiply the shared
block by \(1-r^2\). Its diagonal blocks are
\((1+2r^2)I_4,(1+r^2)I_6\), and the off-diagonal block is
\(-rM\) for the incidence matrix with \(MM^\top=2I+\one\one^\top\).
Taking the Schur complement gives one null direction at
\(|r|=1/\sqrt2\), changing from positive to negative.

A joint extension already fails for \(|r|>1/3\). In fact put
\(Y_i=\prod_{j\ne i}\sigma_j\). This transformation is its own inverse.
The first moments of \(Y\) equal \(r\), its second and third mixed
moments vanish, and only the fourth remains free. A candidate law is
\(2^{-4}(1+r\sum_iY_i+a\prod_iY_i)\). Positivity in the weak sense
is equivalent to \(4|r|-1\le a\le1-2|r|\). Thus this example's
negative direction occurs outside the marginal polytope.

The table counts a joint extension even if some of its cells vanish.
\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Range & Joint extension & Negative index\\
\midrule
\(0\le |r|\le 1/3\) & Yes & 0\\
\(1/3< |r|\le 1/\sqrt2\) & No & 0\\
\(1/\sqrt2< |r|<1\) & No & 1\\
\bottomrule
\end{tabular}
\end{center}
At \(|r|=1/3\) the only choice of \(a\) forces zero cells.
At \(|r|=1/\sqrt2\) the Hessian has a one-dimensional kernel.

\subsection{A simply connected family with quadratic negative index}
Start with the eight points of \(\F_2^3\). Each triple \(x,y,z\)
determines the fourth point \(x+y+z\) of its plane, so there are
\(\binom83/4=14\) planes. For each of seven nonzero differences
the four pairs with that difference form one \(K_4\). For larger
systems we repeat this construction on lines of eight points.

\begin{theorem}[Realizable quadratic index]\label{thm:affine}
For \(n=8^h\) with integer \(h\ge1\), there is a simply connected region complex
on \(n\) binary spins with maximal faces of size four and beliefs
of the form \eqref{eq:pure} with \(r_F\in\{0,r\}\).
For \(1/2\le r<1\) these beliefs are stationary and admit full-support
joint extensions. The Hessian is nonsingular with negative index
\(m=n(n-1)/8\) for \(1/2<r<1\). At \(r=1/2\) its nullity is \(m\)
and its negative index is zero. For \(1/2\le r<1\) the only pole of
\(\zeta_{\cP,b}\) in \(0<v\le1\) has order \(m\) and lies at
\(v_*=1/(2r)\).
\end{theorem}
The extending joint law need not be the Gibbs law of the chosen
potentials. Stationarity concerns the variational objective, whereas
realizability concerns the existence of a joint extension.

\begin{proof}
\emph{Step 1. Specify the complex and the tables.}
Index the spins by \(\F_8^h\), viewed also as a vector space over
\(\F_2\). Use all affine two-planes over \(\F_2\) as maximal faces,
of the form \(F=\{x,x+a,x+b,x+a+b\}\) for distinct nonzero \(a,b\).
Include all nonempty subfaces. Every triple is contained in a unique
plane. In particular the complete two-skeleton is present and
every edge loop contracts by triangulating from one vertex. Use
\eqref{eq:pure} with parameter \(r\) on the planes contained in
an affine \(\F_8\)-line, and zero on the rest.

\emph{Step 2. Count the graph components.}
In the split graph the singleton--triple edges form stars. Each pair
has a unique supporting \(\F_8\)-line and a nonzero difference vector.
On that line the pairs with this difference form a perfect matching
of its eight points. Any two of the four pairs are complementary in
a plane of weight \(r\). Thus after zero-weight edges are removed,
the pairs form \(\binom n2/4=m\) disjoint copies of \(K_4\).
The stars have positive Hessian and trivial zeta function.
Each \(K_4\) has one eigenvalue \((1-2r)/(1+r)\) and three equal
to \((1+r+2r^2)/(1-r^2)\) in \eqref{eq:A}. Proposition~\ref{prop:split}
now gives the index and nullity. With \(t=vr\), the Ihara--Bass
formula of Section~\ref{sec:edges} gives
\[
 \zeta_{\cP,b}(v)^{-1}
 =\big[(1-t^2)^2(1-3t+2t^2)(1+t+2t^2)^3\big]^m .
\]
The factor \(1-3t+2t^2=(1-t)(1-2t)\) gives the entire order
\(m\) at \(v_*\). All other factors stay positive on the interval.

\emph{Step 3. Construct a joint law.}
Independently sample a uniform bit \(c\), a uniform
\(\F_2\)-linear functional \(\ell:\F_8^h\to\F_2\), and uniform
\(\F_2\)-linear functionals \(\ell_{ij}:\F_8\to\F_2\), \(1\le i<j\le h\).
Put
\[
 \sigma_x=(-1)^{c+\ell(x)+\sum_{i<j}\ell_{ij}(x_ix_j)} .
\]
The constant bit or the linear term kills all nonempty products of
at most three distinct spins in expectation. In a plane product
the constant occurs four times and the four arguments of the
linear term sum to zero. In characteristic two,
\[
 \sum_{y\in F}y_i y_j=a_i b_j+a_j b_i,
\]
since each term involving \(x\), \(a_i a_j\) or \(b_i b_j\)
appears an even number of times. The remaining exponent is
\(\sum_{i<j}\ell_{ij}(a_i b_j+a_j b_i)\).
Its sign has expectation one if all these minors vanish and zero
otherwise. Vanishing is precisely dependence of \(a,b\) over \(\F_8\).
Mix this law with the uniform law with respective weights \(r,1-r\).
The result has full support and all the required face moments.
\end{proof}

\paragraph{The sign of the pole.}
The direct computation also lets us check the signed count in
Theorem~\ref{thm:inertia}. In the reduced occurrence space of
Section~\ref{sec:sign}, Theorem~\ref{thm:zeta} identifies the
\(m\) constant modes \(x\in\ker H(v_*)\) on the cliques with
\(y=G(v_*)^{-1}Ex\in\ker(I-v_*T_K)\).
The pole order is the algebraic multiplicity of \(2r\) in \(T_K\),
since the local factors are nonsingular and the image of \(T\)
lies in \(K\). Thus these vectors span the entire generalized
eigenspace. As \(E^\top Wy=0\) and \(y+v_*Uy=Ex\),
\[
 B[y]=y^\top Wy=-v_*y^\top WUy
      =v_* x^\top H'(v_*)x
      =-\tfrac23\|x\|^2 .
\]
The last equality follows by differentiating \((1-2vr)/(1+vr)\).
Hence \(q_{2r}=m\) and \(p_{2r}=0\). At \(r=1/2\) the endpoint
term subtracts exactly the \(m\) null directions, leaving index zero.

\paragraph{How many linear statistics give convex fibers?}
By the kernel bound in Section~\ref{sec:plaquettes}, the index
gives a lower bound on the linear retention rank. Full support makes every affine marginal direction available because
one can perturb the joint law by small multiples of any Walsh contrast
on a face. Conversely, retaining all singleton and pair moments makes
every fiber convex since the triples have coefficient zero and the
planes have positive coefficient. The minimum common linear retention
rank for convex fibers therefore lies between \(n(n-1)/8\) and
\(n+\binom n2\), also on realizable beliefs.

For \(n=8\) the bounds are 7 and 36. The split graph explains
the lower number directly. The upper number counts all 8 spin
means and all 28 pair moments, including those belonging to the
same \(K_4\). The block decomposition alone does not show which
of them can be dropped, since it was derived at the special
tables \eqref{eq:pure} and convexity is required on entire fibers.

\clearpage
\section{Discussion}
The two parameters serve different purposes. With standard counts
on an intersection-closed family, \(v\) records walk length and
retains the cancellation of words inside a region. It interpolates
covariances and need not trace a path of beliefs. The signed count
uses the form on occurrences. With \(z\) the forms decrease
monotonically, so the first pole measures how far the negative
coefficients can be scaled on a fixed fiber. The upper-set test
extends to arbitrary families. We have no corresponding cancellation
theorem without intersection closure.

\paragraph{What must be retained?}
A fixed linear statistic has a single kernel. Conditional tables
can change that kernel with the fiber. On the grid this reduces
three linear coordinates to two conditional probabilities.
In the affine-plane family even full-support joint extensions
allow an index of \(n(n-1)/8\), whereas on the tetrahedron the
joint extension fails before any negative direction appears.
Determining the linear retention rank within
\([n(n-1)/8,n+\binom n2]\) for the planes remains open.
One possible route is to look for a positive sum of Hessians
with a larger negative subspace, as on the grid.

\paragraph{What does conditioning preserve?}
The zeta factorization holds for fixed slice parameters. The
reduction to a full box on a disjoint union requires independent
variation across slices. It remains to determine the
dimension when the conditional fields come from one shared boundary.
Likewise the static determinant detects whether the ratio
update in Appendix~\ref{app:gauge} has eigenvalue one, but the other eigenvalues
depend on the arrows used. A stability test for general message
updates would have to account for this choice.

\appendix
\section{The determinant of a ratio update}\label{app:gauge}

The static zeta function detects eigenvalue one of the synchronous
ratio update defined here. Other eigenvalues can depend on redundant
arrows. We use the intersection and counting assumptions and regional
bases as in Section~\ref{sec:zeta}, with functions taken modulo
constants. For \(R\supseteq S\) write \(I_{RS}\) for pullback of
functions. Let \(\Xi\) have blocks \(I_{RS}\) for all these inclusions
and zero otherwise. Thus \(\Xi\) is triangular with identity diagonal.

Choose arrows \(R\to S\) generating strict inclusion, for example all
cover relations. Each message \(m_a\) is a log function on its target
\(S\). Let \(D\) add it to \(S\) and subtract \(I_{RS}m_a\) at \(R\),
summing over arrows. In this appendix \(D\) denotes this linear map.
Then \(L=\ker D^\top=\im E\), since consistency on the arrows implies
consistency on all inclusions. Put \(U_0=\im D=L^\perp\).
For local log potentials \(h\), define regional natural parameters,
beliefs and the synchronous update by
\[
 \theta=\Xi(h+Dm),\qquad b_R\propto\exp\theta_R,\qquad
 m_a^+=m_a-r_a,\qquad
 r_a=[\log b_S-\log(b_R\downarrow S)].
\]
Here \(b_R\downarrow S\) is the marginal and brackets denote the
class modulo constants. Only \(Dm\) affects the beliefs, so we take
the quotient by \(\ker D\).

At a positive consistent belief let \(\Sigma=G(1)\),
\(G_{\rm arr}=\bigoplus_{a:R\to S}\Sigma_S\) and
\(\mathcal L=DG_{\rm arr}^{-1}D^\top\).
Write \(\operatorname{pdet}\) for the product of positive eigenvalues
of a positive semidefinite matrix.

\begin{prop}[The synchronous ratio update]\label{prop:ratio}
Fixed points on message classes correspond bijectively to positive
stationary beliefs. At such a point the derivative \(\bar J\) on
the quotient satisfies
\begin{equation}\label{eq:dynamic}
 \det(I-\bar J)=\frac{\operatorname{pdet}\mathcal L}{\det(E^\top E)}
            \left(\prod_R\det\Sigma_R\right)\det H(1),
 \quad \ker(I-\bar J)\cong\ker H(1).
\end{equation}
\end{prop}
\begin{proof}
At a quotient fixed point \(Dr=0\). In representatives this means
one constant per region. Their sum is zero, as seen by evaluating
all functions on the same full configuration and canceling each arrow.
Pair the equation with the regional expectations. The pairing sums the two directed relative
entropies between \(b_S\) and \(b_R\downarrow S\) over each arrow,
since each residual pairs with \(b_S-b_R\downarrow S\), a signed
table of mass zero. The choice of representative therefore cancels.
Hence the beliefs are consistent. Conversely
\(\Xi^\top WE=E\) by \eqref{eq:mobius}, so the stationarity condition
\(E^\top(W\theta-h)=0\) is equivalent to
\(\Xi^{-1}\theta-h\in U_0\). This determines a unique message class
for every positive stationary belief, and its residuals vanish.

Differentiating expectation parameters
gives \(\Sigma\,d\theta\). Converting the difference of the two marginal
expectations on each arrow back to natural parameters gives
\(dr=G_{\rm arr}^{-1}D^\top \Sigma\,d\theta\). The quotient derivative in \(Dm\)
coordinates is therefore
\[
                  \bar J=(I-\mathcal L\Sigma \Xi)|_{U_0}.
\]
Let \(Q_0,Q_1\) have orthonormal columns spanning \(U_0,L\)
respectively, with \(Q_1=E(E^\top E)^{-1/2}\). Put \(M=\Sigma \Xi\).
In the \(Q_0\) basis the required determinant factors as
\(\det(Q_0^\top \mathcal L Q_0)\det(Q_0^\top M Q_0)\).
Jacobi's complementary minor identity gives the second factor as
\(\det M\det(Q_1^\top M^{-1}Q_1)\). Now
\(E^\top M^{-1}E=E^\top W\Sigma^{-1}E=H(1)\) and \(\det \Xi=1\).
The kernel isomorphism sends \(x\in\ker H(1)\) to
\(M^{-1}Ex\in U_0\). Its inverse recovers \(Ex=My\) for
\(y\in U_0\) with \(\mathcal L My=0\).
By Theorem~\ref{thm:zeta} the multiplier of \(\zeta_{\cP,b}(1)^{-1}\) in
\eqref{eq:dynamic} is strictly positive and equals
\[
         \frac{\operatorname{pdet}\mathcal L}{\det(E^\top E)}
                         \prod_R\det\Sigma_R^{1-c_R}.\qedhere
\]
\end{proof}

\paragraph{Dependence on the arrows.}
At an independent uniform belief choose orthonormal tensor contrasts.
Each contrast gives a graph on the regions in which it occurs, joined
by arrows carrying it. This graph is connected by intersection closure.
The corresponding block of \(\mathcal L\) is its unweighted Laplacian and
the block of \(E^\top E\) is its vertex count. By the matrix-tree
theorem their ratio of pseudodeterminant to vertex count is the number
of spanning trees. The positive multiplier is the product of these
counts, once per contrast.

For example take uniform binary beliefs on \(123,12,23,2\).
Only \(123\) has nonzero counting number and the static zeta function
is identically one. For the contrast on site 2, the cover graph is
a square, and taking all inclusions adds the diagonal from \(123\)
to \(2\). The spanning tree counts are 4 and 8. All other contrasts
give trees or single vertices. In the order \(2,12,23,123\) the
corresponding \(\Xi\) has rows
\((1,0,0,0),(1,1,0,0),(1,0,1,0),(1,1,1,1)\).
Restricting \(I-\mathcal L \Xi\) to the sum-zero subspace gives characteristic
polynomials \((x+1)(x^2+1)\) and \((x+1)(x^2+x+2)\), respectively.
Thus the update using all strict inclusions has eigenvalues of modulus \(\sqrt2\)
even at a positive definite variational Hessian. The kernel statement
in \eqref{eq:dynamic} is compatible with both spectra.

\clearpage
\begingroup
\small
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\endgroup

\end{document}